\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdftitle={Three loops and one open set in the complex geometry of integers},
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers XLV}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]

\newtheorem{lem}[thm]{Lemma}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\cA}{\mathcal A}
\newcommand{\cO}{\mathcal O}
\newcommand{\cE}{\mathcal E}

\newcommand{\cT}{\mathcal T}

\newcommand{\norm}[1]{\lVert #1\rVert}

\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\GL}{GL}
\begin{document}
\title[Three loops and one open set]{Three loops and one open set in the\\ complex geometry of integers}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the forty-fifth paper in the series \emph{Complex Geometry of Integers}.}
\begin{abstract}
We study two inverse problems for triangular connections on the
Gaussian punctured plane. For the full compatible divisor kernel,
three fixed based loops determine the signed complex parameter
from the sequences of words whose actions converge pointwise to the
identity. Every fixed pair admits indistinguishable parameters at
arbitrarily large separation. The proof extracts two complex
multipliers, certifies their orientation by interval arithmetic and
reduces each pair to at most one recurrent meromorphic invariant.
For a wider class of connections, countably many membership tests
in one open set determine the normalized holomorphic solution and
the connection in its given frame. Even full transport to finitely
many endpoints can miss an entire change in the middle coefficient.
\end{abstract}
\maketitle

\section{Two inverse problems}

Consider the two phases
\begin{equation}\label{eq:phases}
 u(t)=2^{-\ii t/2},\qquad
 v(t)=(7/\sqrt{26})^{\ii t},\qquad
 t\in\cT=\{t\in\C:|\Im t|<1\}.
\end{equation}
At $t=140\pi/\log 2$ the first has completed $35$ clockwise turns.
The second has completed $70\log(7/\sqrt{26})/\log 2$ turns
counterclockwise, about $31.999454409$. Its direction is about
$0.196413^\circ$ clockwise from the positive real axis.
The two phases determine $t$ exactly, yet arbitrarily distant real
parameters return arbitrarily close to their starting values.

Our first problem is to obtain these phases from qualitative data
about loops. For a fixed ordered list of based loops, take all finite
words in the loops and their inverses. Each test specifies an infinite
sequence of such words and asks whether its returns converge
pointwise to the identity on a prescribed countable fibre. The data
consist of the set of all sequences with answer yes. We count the
loops in the list. A loop may itself be a composite. Parameters
are compared one at a time, with no path of intermediate parameters
given to the observer.

\begin{thm}[Minimum number of loops]\label{thm:main}
For the full compatible kernel $r$ of Section~\ref{sec:model}, with
$M=840$, shift $h=12$ and residue class $1$, the positive meridians at
\[
 A=841,\qquad D=5+35\ii,\qquad C=7+35\ii
\]
with the accesses of Section~\ref{sec:three} separate all
$t\in\cT$ by these tests. With the zero parameter marked, the
tests recover \eqref{eq:phases} and hence $t$, including its sign.
For any two fixed based loops and any $H>0$ there are $t,t'\in\cT$
with $|t-t'|>H$ giving the same answers to every test on that pair.
\end{thm}

The second problem asks for the actual coefficient in a fixed
frame. Prescribing the divisor series and knowing $t$ already
specifies a connection. To test the analytic coefficient independently,
we allow a larger class with freedom in its regular part.

\begin{thm}[One open set]\label{thm:side}
For each of the three systems in Section~\ref{sec:model}, and under
the structural hypotheses in Section~\ref{sec:one}, a marked seed
and countably many one-bit tests of membership in a single open set
determine the normalized fundamental matrix on the universal cover
and the connection. At a fixed parameter the physical endpoints
can all be distinct. For a jointly holomorphic family with known
parameter coordinates one countable schedule suffices for the
whole family. In the class allowing entire additions to the middle
coefficient, any prescribed finite set of endpoints is insufficient,
even with all based monodromy, all principal parts and complete
transport matrices to those endpoints.
\end{thm}

The tests in the two theorems have different inputs. The first
theorem uses no membership tests and places no bound on the
number of sequences tested. The second uses repeated actions of
known paths followed by a single binary observation. Neither
assertion supplies a noise tolerance or a finite stopping rule.

\subsection*{Related work}
Parallel transport as a functor encodes a connection with its
geometric structure \cite{SW}. We retain only a convergence
predicate in the first problem. Our lower bound uses real
translations of holomorphic functions on a strip, a standard
setting for almost periodicity \cite{FU}. We give the recurrence
argument for the divisor series directly. In the second problem,
affine shifts give scale information in sign measurements, as in
the finite-dimensional setting of Knudson, Saab and Ward \cite{KSW}.
Here loop commutators generate the shifts. Uniqueness from real
parts is related to the determination of harmonic functions on
intersecting sets \cite{FGJ}. Our sample locations approach a
single point, and the proof recovers successive Taylor coefficients.
The assertions concern the specified family and the stated
observations.

Two earlier papers in this series \cite{H29,H31} study when rank-two
systems on the punctured lattice distinguish elements of the fundamental
group. Here we fix a list of loops and ask when their convergence tests
distinguish parameters in a rank-three system.

\section{The equations and the observations}\label{sec:model}

\subsection{The three divisor kernels}
Set $\cO=\Z[\ii]$, $X=\C\setminus\cO$, $d=2\pi\ii$ and $q=\ee^{-1}$.
We mark the complex coordinate, an ordinary basepoint $o$, and
the directions and accesses of the loops. Equivalently, on the
filled plane one can mark the origin, the two translations by $1$
and $\ii$, and doubling, subject to simultaneous topological
conjugacy to these standard operations. A change between two such
coordinates fixes all dyadic lattice points and so is the identity.

For $\alpha\in\cO\setminus\{0\}$ consider ordered factorizations
$JL=(\alpha)$ into two nonzero proper integral ideals of $\cO$.
Let $N$ denote ideal norm. The Gaussian kernel $g$ uses all these
factorizations. The compatible kernel $r$ takes the terms with
$J=m\cO$ for a positive integer $m\ge2$. In both cases put
\[
 \beta_t^w(\alpha)=\sum_{JL=(\alpha)}^{w}
       \exp\left(\frac{\ii t}{2}\log\frac{NJ}{NL}\right),
       \qquad w\in\{r,g\}.
\]
The weight at zero is zero. In $r$ the summand is
$(m^2/|\alpha|)^{\ii t}$, where $m$ divides both coordinates and
$m<|\alpha|$. The integer kernel $U$ uses only the real positions
and has weights
\[
 \beta_t^U(n)=\sum_{\substack{ab=|n|\\a,b\ge2}}(a/b)^{\ii t}
 \quad(n\ne0),\qquad \beta_t^U(0)=0 .
\]
All powers of positive numbers use the real logarithm. We use
$U$ on $X$ by restriction. The functions entering the differential
equation are
\begin{align}
 K_t^w(z)&=\sum_{\alpha\bmod\cO^\times}
       \beta_t^w(\alpha)\frac{4z^3}{z^4-\alpha^4}
       &&(w=r,g),\label{eq:kernel}\\
 K_t^U(z)&=\sum_{n\ge2}\beta_t^U(n)\frac{2z}{z^2-n^2}.
 \notag
\end{align}
In the first sum take one representative of each nonzero orbit
under the four units. The full $r$ includes every such orbit with
its prescribed weight, including all off-axis contributions.

These sums converge normally on compact subsets of $X\times\cT$.
Indeed, on $|\Im t|\le\delta<1$ the integer tail is bounded on
compact $z$-sets by a constant times
$\sum_{a,b\ge2}(ab)^{-2+\delta}$. For $r,g$ the corresponding
majorant is a constant times
$\sum_{J,L}(NJ\,NL)^{-2+\delta/2}$, finite by counting Gaussian
generators in annuli. These estimates are uniform in $\Re t$.
They also justify the principal parts obtained by separating off
a finite set of orbits.

\subsection{The frame}
Suppress the kernel label and put
\begin{equation}\label{eq:coeff}
 \begin{aligned}
 a(z)&=\frac{\pi}{840}\cot\frac{\pi(z-1)}{840},&
 k(z)&=a(z)/d,\\
 l(z)&=K_0(z-12)/d,&
 r_+(z)&=K_0(z+12)/d=l(z+24),\\
 b(z,t)&=K_t(z)/d .
 \end{aligned}
\end{equation}
We call $k$ the gate. The subscript on $r_+$ distinguishes the right
coefficient from the kernel label $r$. On the universal cover of $X$
use the column convention
\begin{equation}\label{eq:sys}
 F'=\cA F,\qquad
 \cA=\begin{pmatrix}0&k&0\\0&-l&b\\0&0&-l-r_+\end{pmatrix},
 \qquad
 F=\begin{pmatrix}1&X_1&Z\\0&f&Y\\0&0&g_1\end{pmatrix},
 \qquad F(o,t)=I .
\end{equation}
The derivative is in $z$. All transports along fixed paths are
holomorphic in $t$ by the uniformly convergent iterated-integral
series. We impose no transport in the parameter direction.
The reflection $u^*(z)=\overline{u(\bar z)}$ satisfies
$k^*=-k$ and $l^*=-l$, by conjugation of the zero-phase weights.

For a loop with return $T$ the diagonal is
$(1,\ee^{-\lambda},\ee^{-\lambda-\mu})$ for integers
$\lambda,\mu$ obtained by winding against the residues of $d\,l(z)$ and
$d\,r_+(z)$, where $d=2\pi\ii$. Set
\[
 x(T)=T_{12}/T_{22},\qquad y(T)=T_{23}/T_{33}.
\]
Matrix words act from right to left and $[S,T]=STS^{-1}T^{-1}$.
Then
\begin{equation}\label{eq:cocycle}
 x(TS)=x(T)+\ee^{\lambda}x(S),\qquad
 y(TS)=y(T)+\ee^{\mu}y(S).
\end{equation}
The upper left block is independent of $t$. The right column above
the diagonal depends holomorphically on $t$.

\begin{lem}[Access factors]\label{lem:access}
Let $T$ be a positive meridian at $\alpha$, reached by a fixed
access path ending in a straight segment. If $l$ is regular there,
then $x(T)=d\,\Res_\alpha(k)f(\alpha)$.
If $r_+$ is regular there, then
$y(T)=d\,\Res_\alpha(b)(g_1/f)(\alpha)$.
Here the scalar factors are continued along the access.
If $d\,\Res_\alpha l=1$ and $k$ is regular there, then
\[
 x(T)=(\ee-1)\lim_{z\to\alpha}\int_o^z k f\,dz .
\]
\end{lem}
\begin{proof}
We have $X_1'=kf$, $(Y/f)'=b\,g_1/f$ and
$(g_1/f)'=-r_+g_1/f$. In the regular cases the outgoing and
return integrals cancel, leaving the stated residues. In the last
case $f$ is a nonvanishing regular factor times
$(z-\alpha)^{\ii/(2\pi)}$. It is bounded along the final segment
and through one turn. The small circular integral tends to zero
and the return segment has factor $q$. Dividing $(1-q)$ times
the outgoing integral by $q$ proves the formula.
\end{proof}

\subsection{The fibre and its topology}\label{sec:fibre}
Let $\Gamma=\pi_1(X,o)$ and let $\rho_t$ denote the returns of
\eqref{eq:sys}. Define
\[
 \Lambda_t=\sum_{\gamma\in\Gamma}\Z\rho_t(\gamma)e_3,\qquad
 \mathcal D=\{(t,\xi):\xi\in\Lambda_t\}\subset\cT\times\C^3
\]
with its subspace topology. The fundamental group is countable,
since loops can be represented in an exhaustion by disks with
finitely many punctures. Each $\Lambda_t$ is countable, invariant
under the returns and totally disconnected. It need not be discrete.

Use the suspension of $\mathcal D$ over $X$ with these returns.
On a simply connected chart reached by a chosen path, transport
identifies the fibre with $F(z,t)\Lambda_t$ in solution coordinates.
Changing the path amounts to an invertible return on $\Lambda_t$.
The local maps and their inverses are continuous. For fixed $t$
these charts give existence and uniqueness of lifts of paths with
specified starting point, since a continuous path in the constant
fibre is constant. This is the lifting structure used below.

The fibre spans $\C^3$. Indeed Section~\ref{sec:one} constructs
returns $C_0,J$ with $(C_0-I)e_3$ having nonzero second entry and
$(J-I)e_3$ a nonzero multiple of $e_1$. These vectors and $e_3$
belong to $\Lambda_t$. For every sequence of words $W_n$,
\begin{equation}\label{eq:eqconv}
 W_n\xi\longrightarrow\xi\ \text{for all }\xi\in\Lambda_t
 \quad\Longleftrightarrow\quad W_n\longrightarrow I
 \ \text{as matrices}.
\end{equation}
The three spanning vectors prove the forward implication. The
observer needs none of their numerical coordinates. The full fibre
is retained also when the allowed words use only two or three
specified returns.

\section{Extraction from three based loops}\label{sec:three}

For this section use the full $r$ in \eqref{eq:kernel}. Letters
$A,D,C$ denote both the indicated punctures and their returns.
Take any fixed access to $841$. For the two nonreal punctures take
a common path from $o$ to $6.5+35\ii$, then follow the horizontal
line towards the respective punctures. Bypass $6+35\ii$ by a
small semicircle. The three contents, meaning the greatest common
divisors of the absolute coordinates at the left, middle and
right positions, are all one there. The gate is regular too.
The bypass can thus be filled for computing transport.
Each meridian returns along the reverse of its own access.

\begin{center}
\small
\begin{tabular}{@{}lccccc@{}}
\toprule
Puncture & $d\,\Res k$ & $d\,\Res l$ & $d\,\Res r_+$ &
first factor $m$ & $d\,\Res b$\\
\midrule
$A=841$ & 1 & 0 & 0 & 29 & $1$\\
$D=5+35\ii$ & 0 & 1 & 0 & 5 & $2^{-\ii t/2}$\\
$C=7+35\ii$ & 0 & 1 & 0 & 7 & $(7/\sqrt{26})^{\ii t}$\\
\bottomrule
\end{tabular}
\end{center}
Here $829,853$ are prime. The outside contents at $D,C$ are
$(7,1),(5,1)$, respectively. There is a unique allowed first
factor at each centre. By Lemma~\ref{lem:access}, writing $v_T=y(T)$,
\begin{equation}\label{eq:raw}
 v_A=c_A,\qquad v_D=c_Du(t),\qquad v_C=c_Cv(t),
 \qquad c_Ac_Dc_C\ne0 .
\end{equation}
The constants depend on the accesses and are independent of $t$.

\subsection{Producing an oriented real basis}
Set $P_1=[D,A]$, $P_2=[D,C]$. Equation \eqref{eq:cocycle} gives
\begin{align}
 P_j&=I+x_j E_{12}+z_j E_{13}, \notag\\
 x_1&=(\ee-1)x(A),&
 x_2&=(\ee-1)(x(C)-x(D)).\label{eq:xs}
\end{align}
Here $E_{ij}$ denotes the elementary matrix. Since $A$ is unipotent,
\begin{equation}\label{eq:basis}
 W_j=[P_j,A]=I+x_j v_A E_{13}.
\end{equation}
The next lemma fixes the complex orientation before any recovery of
$t$. Its verification uses the full series for $r$.

\begin{lem}\label{lem:orientation}
For the specified accesses, $x_1\ne0$ and $\Im(x_2/x_1)>0$.
\end{lem}
\begin{proof}
The access formulas and cancellation along the common path give
\begin{equation}\label{eq:oratio}
 x(A)=f(841),\qquad
 \frac{x_2}{x_1}=(\ee-1)\int_D^C k(z)\frac{f(z)}{f(841)}\,dz .
\end{equation}
The first factor is nonzero. The integral is taken from left to
right on the continued branch. Put $z_0=-6+35\ii$ and let $H(s)$
be the primitive difference of $K_0^r$ from $829$ to $z_0+s$,
with an imaginary constant removed to make $H(0)$ real. Thus
$H'(s)=K_0^r(z_0+s)$. The real part of the difference is path
independent since the periods lie in $2\pi\ii\Z$. From $f'=-lf$,
\[
 f(6+35\ii+s)/f(841)=c_0\exp(\ii H(s)/(2\pi)),\qquad c_0>0 .
\]
Changing the common stem or the access to $841$ only rescales this
expression by a positive constant. We obtain
\begin{align}
 \Im(x_2/x_1)&=-\frac{(\ee-1)c_0}{2\pi}\,\mathcal I,\notag\\
 \mathcal I&=\Re\int_{-1}^1 a(6+35\ii+s)
               \exp(\ii H(s)/(2\pi))\,ds .\label{eq:int}
\end{align}
The interval calculation in Appendix~\ref{app:cert} proves
$-54.6<\mathcal I<-53.4$. This proves the sign. Independent changes
of the two nonreal accesses would require a new check.
\end{proof}

\subsection{Convergence as a coordinate test}
For $T=D,C$ the lower block is
$q\left(\begin{smallmatrix}1&v_T\\0&1\end{smallmatrix}\right)$.
Right multiplication on the top row gives, for $m\in\Z$,
\[
 T^{-n}P_j^m T^n
 =I+m q^n\big(x_j E_{12}+(z_j+n x_jv_T)E_{13}\big).
\]
Let $r_n$ be a nearest integer to $\ee^n/n$. Then
$r_n q^n\to0$ and $n r_nq^n\to1$. By \eqref{eq:eqconv} the
test of the sequence
\begin{equation}\label{eq:words}
 T^{-n}W_1^{a_n}W_2^{b_n}P_j^{-r_n}T^n
\end{equation}
answers yes exactly when
\begin{equation}\label{eq:success}
 \ee^{-n}(a_nx_1+b_nx_2)v_A\longrightarrow x_j v_T .
\end{equation}
The two numbers $x_1v_A,x_2v_A$ are a positively oriented real
basis of $\C$ by Lemma~\ref{lem:orientation}. Successful integer
sequences exist by rounding the two real coordinates of the target
after multiplication by $\ee^n$. Every successful sequence gives
the same limit of $\ee^{-n}(a_n,b_n)$. Reading this limit for
$j=1,2$ gives both columns of the real matrix $R_T$ of multiplication
by $v_T/v_A$ in that basis.

For $a_T=\tr(R_T)/2$ the multiplier is
\[
 v_T/v_A=a_T+\ii\,\operatorname{sgn}((R_T)_{21})
                    \sqrt{\det(R_T)-a_T^2}.
\]
Indeed the oriented area of a vector and its image has sign equal
to that of the imaginary part of the multiplier. This also covers
real multipliers. Dividing by the two values at the marked zero
parameter removes $c_D/c_A,c_C/c_A$. This operation uses the same
three loop names at the calibration point. The word test itself
never returns a matrix entry.

\subsection{Parameter and topology}
Equality of $u$ forces a real parameter difference in
$(4\pi/\log 2)\Z$. Equality of $v$ forces that difference into
$(2\pi/\log(7/\sqrt{26}))\Z$. A nonzero intersection would make
$2\log(7/\sqrt{26})/\log 2$ rational, contrary to the exponent of
$7$ in $49/26$. This proves the upper bound of
Theorem~\ref{thm:main}.

Write $\Phi=(u,v)$. Positive integer multiples of the first period
give a subsequence tending to infinity with $\Phi(t_n)\to\Phi(0)$
by recurrence of an irrational rotation. Thus $\Phi^{-1}$ is
discontinuous for the subspace topology, in particular at $\Phi(0)$.
This is an obstruction to stable global inversion of the phase pair.

For completeness, every continuous path in the image lifts
continuously to $\cT$. Lift $u$ by a continuous logarithm starting
at the true initial parameter. This gives a candidate differing
pointwise from the true parameter by an integral first period.
The ratio between the given $v$ and the candidate $v$ is continuous
and lies in a countable subgroup of the circle. It starts at one,
so it stays one and injectivity proves the assertion. Declaring
a set open when its inverse image on every continuous path is
open therefore gives the usual strip topology. Indeed any failure
of openness in the strip is witnessed by a convergent sequence,
which can be joined by straight segments to make such a path.
The local charts are translates of $(2\ii/\log2)\log u$.
If a continuous parameter path from zero is supplied in advance,
one phase alone can be lifted along it. The lower bound below uses
no such information.

\section{Every fixed pair has collisions}\label{sec:two}

We first isolate a two-generator fact about upper triangular
matrices. The argument concerns convergence of words to the
identity. In its last case, equality of the chosen scalar need
only preserve this convergence.

\begin{lem}\label{lem:pair}
Consider two matrices depending holomorphically on a parameter
in a connected strip,
\[
 M_j=\begin{pmatrix}B_j&w_j\\0&d_j\end{pmatrix},\qquad
 B_j=\begin{pmatrix}1&p_j\\0&r_j\end{pmatrix},\quad
 r_j=\ee^{-a_j},\quad d_j=\ee^{-a_j-c_j}\quad(j=1,2),
\]
where $p_j\in\C$, $a_j,c_j\in\Z$ are fixed and $w_j$ are columns
of height two. Off a discrete exceptional set, equality of at most
one meromorphic scalar, rational in the four variable entries with
constant coefficients, suffices for agreement of all convergence
tests on the pair.
\end{lem}
\begin{proof}
A common change of basis at a fixed parameter preserves matrix
convergence of all word sequences. It need not identify the two
countable fibres, by \eqref{eq:eqconv}. Define
\[
 L:\C^2\to\C^2\oplus\C^2,\qquad
 Lh=((B_1-d_1I)h,(B_2-d_2I)h).
\]
Conjugation by a shear in the last column translates
$w=(w_1,w_2)$ by $\operatorname{im}L$, with either sign available.
Block scalings multiply $w$ by a common nonzero scalar. We also
use common changes of the first two coordinates. For each rank
or zero test below take its generic value. This deletes the zeros
of only finitely many nonzero minors, coordinates and denominators.
A nonzero projective pair can then be read in one affine chart.

\smallskip
\noindent\emph{Rank two.}
The quotient by $\operatorname{im}L$ has dimension two. Its zero
class is a single orbit under these operations. Otherwise a
projective coordinate determines the orbit.

\smallskip
\noindent\emph{Rank zero.}
Here $B_j=d_jI=I$. The pair of columns is acted on by
$\GL_2(\C)$ on the left. The kernel of the two-column matrix
determines its orbit, by extending an isomorphism between its images.
Only rank one requires a projective coordinate.

\smallskip
\noindent\emph{Rank one, with $\ker L\ne\C e_1$.}
A common kernel vector has nonzero second component. Thus
$d_j=r_j$ for both $j$, and using that vector as the second
basis vector simultaneously diagonalizes the two blocks.
The first row of the column pair is taken modulo the nonzero
direction $(1-r_1,1-r_2)$ and scaled, leaving only a zero test.
The other row can be scaled independently, leaving at most one ratio.

\smallskip
\noindent\emph{Rank one, with $\ker L=\C e_1$ and $r_1=r_2=1$.}
Both $d_j=1$ and $p=(p_1,p_2)\ne0$. Write $z,y$ for the first
and second rows of the column pair. The translation adds multiples
of $p$ to $z$, and a shear commuting with the two $B_j$ adds
multiples of $y$ to $z$. If $p,y$ are independent one can kill
$z$, leaving just $[y]$. If $y=\lambda p$, the scalar $\lambda$
and the coordinate of $z$ modulo $p$ are subject to common scaling.
Their projective pair suffices unless both are zero.

\smallskip
\noindent\emph{Rank one, with $\ker L=\C e_1$ and some $r_j\ne1$.}
Again $d_1=d_2=1$. Interchange the loops if necessary so that
$r_1\ne1$. First use a fixed shear to diagonalize $B_1$, then
translate the columns to kill entry $23$ of $M_1$. If entry $23$
of $M_2$ is generically nonzero, normalize it to one by a common
scaling of the first two coordinates. This gives
\[
 M_1=\diag(1,r_1,1)+z_1E_{13},\qquad
 M_2=\diag(1,r_2,1)+pE_{12}+yE_{23}+z_2E_{13},
\]
where $p$ is fixed and $y=0$ or $1$ is fixed. Each matrix acts
as the identity on $E_{13}$ by both left and right multiplication.
For a word with exponent sums $(n_1,n_2)$ the entire dependence
on $z_1,z_2$ is therefore the additive term
$(n_1z_1+n_2z_2)E_{13}$. Inversion changes the sign of this term
for a single generator. The middle diagonal is
$\ee^{-a_1n_1-a_2n_2}$. Convergence forces
$a_1 n_1+a_2 n_2=0$ eventually, by integrality.
For all such words the single value $a_2z_1-a_1z_2$ determines the
additive term. Sequences failing the eventual relation converge
to the identity for neither parameter. This finishes the cases.
\end{proof}

\begin{lem}\label{lem:rec}
There are $h_n\in\R$, $h_n\to+\infty$, such that the return
matrices of any fixed finite list of loops at $t+h_n$ converge
locally uniformly in $t$ to their values at $t$.
\end{lem}
\begin{proof}
Choose integers $h_n>n$ with
$|p^{\ii h_n/2}-1|<1/n$ for the first $n$ rational primes.
For each finite list, powers of the corresponding point of a
compact torus have a convergent subsequence. Differences of
sufficiently widely separated subsequence indices give the
required returns. Every fixed divisor phase therefore recurs.
The uniform bounds after \eqref{eq:kernel} allow passage to the
whole series on compact paths. The iterated-integral expansion,
bounded by the exponential series with argument path length times
a uniform coefficient bound, then gives the same recurrence for
transport. Each loop has a piecewise smooth representative.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:main}]
For any fixed pair of loops, \eqref{eq:sys} gives exactly the
block form of Lemma~\ref{lem:pair}. If no scalar is needed or
it is constant, the conclusion follows on the generic set.
Otherwise call the scalar $s(t)$. Choose a point $t_0$ with
$s'(t_0)\ne0$ and a small closed disk about it on which the
chosen nonvanishing conditions hold and $s-s(t_0)$ has just one
zero, in the interior. By Lemma~\ref{lem:rec}, every denominator
and nonzero test stays nonzero on the translated disk for large
$n$, and $s(t+h_n)\to s(t)$ uniformly on the original disk.
Rouch\'e's theorem gives $t_n$ in that disk with
$s(t_n+h_n)=s(t_0)$. These two parameters have identical tests
and their distances tend to infinity. This proves the stated lower
bound. No homeomorphism of the full actions at the colliding
parameters is asserted.
\end{proof}

\section{One open set and the actual connection}\label{sec:one}

We now specify the larger inverse problem. The observer knows the
marked base, the seed $e_3$ at $o$, the named paths, the form
\eqref{eq:sys}, the shift $r_+(z)=l(z+24)$ and the symmetries
$k^*=-k$, $l^*=-l$. The coefficients are meromorphic on the plane
with at most simple poles in $\cO$. The three functions $k,l,r_+$
are independent of $t$. The middle function $b$ is holomorphic
in the parameter away from the fixed poles, with holomorphic
residues. Only the following local data are required. In the table
$\lambda,\mu$ denote the unscaled endpoint weights
$d\,\Res l,d\,\Res r_+$. We use new letters for the reference loops.
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
System & $G$ & $C_0$ & $L_0$\\
\midrule
$U,r$ & $61$ & $25$ & $1$\\
$g$ & $9+4\ii$ & $3+4\ii$ & $1$\\
\midrule
$d\,\Res k$ & 0 & 0 & 1\\
$(\lambda,d\,\Res b,\mu)$ & $(1,0,0)$ & $(0,1,0)$ & $(0,*,\mu_0)$\\
\bottomrule
\end{tabular}
\end{center}
Here the star is unrestricted and $\mu_0=0$ for $U,r$ and $2$
for $g$. The loops are positive meridians with any fixed accesses.
These data hold for \eqref{eq:coeff}. For example, in $g$ the
left translate of $9+4\ii$ is $-3+4\ii$, the square of a
Gaussian prime, and its centre and right translate have prime
norms $97,457$. The centre $3+4\ii$ is also a prime square,
with adjacent norms $97,241$. At $1$ the left translate $-11$
is inert and $13$ splits. The two centres with unit middle weight,
$25$ and $3+4\ii$, have one admissible factorization into equal
factors. Its phase is one for every $t$.

Thus we may withhold the numerical functions and the full residue
tables. In particular, one may add to $b$ an entire function of
$z$ holomorphic in $t$. We retain a fixed frame throughout this
inverse problem. When we refer to the normalized solution, its
value at the chosen lift of $o$ is $I$.

\subsection{Constructing translations from loops}
By Lemma~\ref{lem:access},
\[
 x(L_0)=f(1)\ne0,\quad y(C_0)=(g_1/f)(C_0)\ne0,\quad
 x(C_0)=0,\quad y(G)=0 .
\]
Let $P=[G,L_0]$. It is unipotent with
$x(P)=(\ee-1)x(L_0)$ and $y(P)=0$, also when $\mu_0=2$.
Consequently
\begin{equation}\label{eq:central}
 \begin{aligned}
 J=[P,C_0]&=I+wE_{13},&
 w&=(\ee-1)x(L_0)y(C_0)\ne0,\\
 G^{-n}J^m G^n&=I+m\ee^{-n}w E_{13}
       &&(m\in\Z,\ n\ge0).
 \end{aligned}
\end{equation}
These identities follow from \eqref{eq:cocycle} and multiplication
of unitriangular matrices. In particular $w$ is independent of
$t$ and the central entries of the reference returns. This also
proves the spanning assertion in Section~\ref{sec:fibre}.

\subsection{One side as topological data}
In the solution coordinates of Section~\ref{sec:fibre} retain the
open set
\[
 \mathcal U=\{(z,t,\xi):\ell(\xi_1)>0\}
\]
on the total space $\cE$ of the suspension. Here $\ell:\C\to\R$
is a fixed real-linear functional with $\ell(w)\ne0$.
One of real and imaginary part always works. Neither $\ell$ nor
$w$ is given numerically. If the three systems are kept together
as a labelled disjoint union, take the union of their three chosen
sets. This is one open set on that space.

There is an equivalent version using only the shapes of connected
components in each fibre. Give
\[
 \cE^+=(\cE\times\{0\})\cup(\mathcal U\times(0,1])
\]
the subspace topology and project to $X\times\cT$. A connected
subset of a fibre projects to a point of the old countable fibre.
Hence the components are precisely singletons or closed intervals.
Collapsing the components within each fibre recovers $\cE$ with its
original topology, since the projection has a continuous zero
section and is therefore a quotient map. The interval components
record $\mathcal U$. Perform the unique path lifts on this quotient
at fixed $t$. No local triviality of the thickened space is needed.

\subsection{Reading the real part of a germ}
Starting at $e_3$, first perform $G^{-n}J^mG^n$ and then follow a
short segment to $z$. Since the first column of $F$ is $e_1$, the
observed bit is
\begin{equation}\label{eq:bit}
 \one_{\{\ell(Z(z,t))+m\ee^{-n}\ell(w)>0\}} .
\end{equation}
One query with $J$ at $o$ determines the sign of $\ell(w)$.
The thresholds $m\ee^{-n}$ have arbitrarily fine spacing. They
determine
\[
 \frac{\ell(Z(z,t))}{\ell(w)}=\Re W(z,t),\qquad W=cZ ,
\]
where $c\in\C^\times$ is independent of $z,t$. This uses the
representation of a real-linear functional on $\C$ by the real
part of complex multiplication. We next arrange the comparisons
so that each observation uses a distinct physical endpoint.

\begin{lem}\label{lem:spiral}
At a fixed $t$, countably many of the bits \eqref{eq:bit} at
distinct endpoints determine the holomorphic germ $W(\cdot,t)$.
If parameter coordinates are known, a single countable family
determines the germ in both variables at $(o,0)$.
\end{lem}
\begin{proof}
Let $\eta=(3+4\ii)/5$ and $z_j=o+2^{-j}\eta^j$. For all sufficiently
large $j$ use the disjoint disks of radius $\delta_j=\ee^{-j^2}$
about $z_j$. In the $j$th disk choose, in advance, a different
point $z_{j,m}$ for each integer $|m|\le\lceil\delta_j^{-1}\rceil$.
Use $n=j^2$ and the matching $m$ there. These are finite lists in
countably many disks. Use the fixed parameter for the first
assertion and $t_j=2^{-\sqrt2\,j}$ in the second.

Put $s_j=\Re W(z_j,t_j)$, writing $t_j=t$ in the fixed case.
All perturbed real parts differ from $s_j$ by at most $K\delta_j$
for a common local derivative bound $K$. If $\ell(w)>0$, choose
the least $m$ giving a positive answer. If $\ell(w)<0$, choose
the least $m$ giving a negative answer, meaning a false bit.
Both outcomes occur for large $j$, since $W(o,t)=0$ and $s_j\to0$.
The chosen $m$ and its predecessor imply
\[
 |s_j+m\delta_j|\le(K+1)\delta_j .
\]
This estimate allows comparisons in the narrow transition region
to occur in any order. The unknown $K$ need not enter the schedule.

For fixed $t$, suppose the coefficients below order $k$ have been
recovered. Subtract their real contributions and multiply by
$2^{jk}$. The result is
$\Re(a_k\eta^{jk})+o(1)$, where $a_k$ is the coefficient of
$(z-o)^k$ and $k\ge1$. Consecutive indices give two real equations
for $a_k$ with determinant of absolute value $|\Im\eta^k|$.
This is positive, since a root of unity would make
$\eta+\eta^{-1}=6/5$ an algebraic integer. The inverses have
bounded norm for this fixed $k$. Taking the limit recovers $a_k$.
The constant term is known to be zero.

For the joint germ order the monomials $(z-o)^k t^a$ by
$\lambda=k+\sqrt2\,a$, with $k\ge1$ and $a\ge0$. The weights
are distinct and only finitely many lie below any bound.
After subtracting the preceding terms and scaling by $2^{j\lambda}$,
absolute convergence on a smaller bidisk makes the remaining
higher terms $o(1)$ by dominated convergence. The observation
error also tends to zero after this scaling. The same two equations
determine the next coefficient. This gives the joint germ.
\end{proof}

\subsection{Recovering the frame from one solution entry}
The recovered germ continues uniquely on the universal cover.
For the whole family use analytic continuation also in $\cT$.
Let $W^{C_0}$ denote continuation first along $C_0$ and then
along the same small path as for $W$. The matrix on this branch
is $F C_0$. Thus
\begin{equation}\label{eq:H}
 H_1=W^{C_0}-W=c\big((C_0)_{13}+y(C_0)X_1\big),
 \qquad H_1'=c\,y(C_0) k f .
\end{equation}
In particular $H_1'$ is not identically zero. Its logarithmic
derivative extends as a single-valued meromorphic function
\[
 D_1=\frac{H_1''}{H_1'}=\frac{k'}k-l .
\]
The marked complex coordinate allows reflection, including when
$o$ is nonreal. The symmetries of the coefficients give
\begin{equation}\label{eq:reflect}
 \frac{k'}k=\frac{D_1+D_1^*}{2},\qquad
 l=\frac{D_1^*-D_1}{2}.
\end{equation}
The logarithmic derivative determines $k$ up to a constant,
fixed by $d\,\Res_1 k=1$. Recover $r_+=l(\,\cdot+24)$ and solve
$g_1'=-(l+r_+)g_1$ with $g_1(o)=1$. Finally
\begin{equation}\label{eq:centre}
 V=\frac{W'}k=cY,\qquad
 B=\frac{V'+lV}{g_1}=cb,\qquad c=d\,\Res_{C_0} B .
\end{equation}
The apparent divisions at zeros of $k$ are removable in $V$ by
\eqref{eq:sys}. The residue refers to the puncture of $C_0$.
The factor $c$ is nonzero and now known. Thus $b$ and $Z$ are
determined. Solving the normalized initial value problem recovers
every entry of $F$ and all transports in the specified frame.

\section{Finitely many endpoints leave an entire ambiguity}\label{sec:finite}

For the gate in \eqref{eq:coeff} all zeros are simple and belong
to $\cO$. Fix any finite set $S\subset X$ of endpoints. Choose a
nonzero entire function $H_0$ vanishing to order at least four at
$\cO\cup S\cup\{o\}$. One choice is the fourth power of
\[
 z\prod_{\alpha\bmod\cO^\times}(1-z^4/\alpha^4)
       \prod_{a\in S\cup\{o\}}(z-a).
\]
The first product ranges over nonzero orbits and converges normally.
Take $H=H_0$ on a single layer. To leave even the entire zero
layer unchanged in a family one may take $H=t^2H_0$. Define
\[
 p=\frac{H'-(l+r_+)H}{k},\qquad
 T=I+pE_{23}+H E_{13}.
\]
The numerator has order at least three at each lattice point, so
$p$ is entire and has order at least two there. Both $p,H$ vanish
at $o$ and $S$. Direct differentiation shows
\[
 \widetilde F=TF,\qquad
 (T'+T\cA)T^{-1}=\cA+(p'-r_+p)E_{23}.
\]
The change in $b$ is entire. If it vanished identically on a layer
with $H\not\equiv0$, the equation $p'=r_+p$ and $p(o)=0$ would give
$p=0$, and then $H'=(l+r_+)H$ with $H(o)=0$ would give $H=0$.

The matrices $T$ are single-valued and equal to $I$ at every
specified endpoint and at the basepoint. Thus all transports from
$o$ to these endpoints, along all possible paths, agree. In
particular the full based monodromy agrees. Without the marked
open set the corresponding suspensions are isomorphic over the
base. The two equations are gauge equivalent but different in
the marked frame. The variation need not satisfy the prescribed
divisor series \eqref{eq:kernel}. This distinction completes
Theorem~\ref{thm:side}.

\appendix
\section{An interval certificate for the orientation}\label{app:cert}

This appendix proves the sign used in Lemma~\ref{lem:orientation}.
We specify the finite sums, analytic remainder bounds and interval
subdivision so that the calculation can be repeated without input
from an earlier numerical table. The accompanying program
\texttt{verify45.py} uses real and complex balls in Arb \cite{Arb}.
All displayed safety bounds below are rounded outwards.

\subsection{A square-lattice potential}
Let $\mathcal R=\{a+b\ii:a\ge1,\ b\ge0,\ a,b\in\Z\}$ and
$R(\alpha)=\beta_0^r(\alpha)$. Away from weighted poles put
\[
 \mathcal L(z)=\sum_{\alpha\in\mathcal R}
 R(\alpha)\log|1-(z/\alpha)^4|,
\]
omitting zero weights. This is the real part of a primitive of
$K_0^r$. In \eqref{eq:int}, $H(0)=\mathcal L(z_0)-\mathcal L(829)$.
A direct disk truncation is expensive at $829$. We separate the
integer first factor $m$ there.

Write $\sigma_\square$ for the Weierstrass sigma function of
$\Z[\ii]$. The canonical product grouped by units and the
trigonometric product give, with $Q=\ee^{-2\pi}$,
\begin{align}
 \sigma_\square(w)
 &=w\prod_{\alpha\in\mathcal R}(1-w^4/\alpha^4)\notag\\
 &=\ee^{\pi w^2/2}\frac{\sin\pi w}{\pi}
  \prod_{j\ge1}\frac{1-2Q^j\cos(2\pi w)+Q^{2j}}{(1-Q^j)^2}.
 \label{eq:sigma}
\end{align}
For the normalization see \cite[23.2.6, 23.2.14, 23.8.6]{DLMF}.
Indeed the half-periods are $1/2,\ii/2$. Rotation makes the
corresponding quasi-period constants $\eta_1,-\ii\eta_1$ and
Legendre's relation gives $\eta_1=\pi/2$.
For real $w$ put
\begin{align*}
 \phi(w)
 &=\log\left|\frac{\sigma_\square(w)}{w(1-w^4)}\right|\\
 &=\frac{\pi w^2}{2}+\log\left|\frac{\sin\pi w}{\pi w(1-w^4)}\right|
    +2\sum_{j\ge1}\frac{1-\cos(2\pi jw)}{j(\ee^{2\pi j}-1)} .
\end{align*}
The sine quotient at $w=1$ has limit $1/4$. Removing the unit
orbit enforces a proper second factor. Consequently
$\mathcal L(x)=\sum_{m\ge2}\phi(x/m)$ for $x=829$, a prime.
The rearrangement is justified by absolute convergence of the
tails. Comparing coefficients of $w^4$ at zero in the logarithm
of \eqref{eq:sigma} after removing $w$ yields
\[
 S_4=\sum_{\alpha\in\mathcal R}\alpha^{-4}
 =\frac{\zeta(4)}2+\frac{4\pi^4}3
                       \sum_{j\ge1}\frac{j^3Q^j}{1-Q^j}.
\]
After $j=16$ the last sum has tail bounded by
$17^3Q^{17}/((1-Q)(1-Q(18/17)^3))$.

Take $D_0=10000$ and sum $\phi(x/m)$ for $2\le m\le D_0$ through
$j=12$. The omitted Fourier tail is at most
$4D_0Q^{13}/(13(1-Q)^2)<10^{-30}$. Add the first outer term
\[
 -(S_4-1)x^4\sum_{m>D_0}m^{-4}.
\]
For the rest, the shell of sup norm $n$ contains $2n$ representatives.
Hence $\sum_{\mathcal R\setminus\{1\}}|\alpha|^{-8}
\le 2\zeta(7)-1<3/2$. The logarithmic remainder is at most
\[
 \frac{3x^8}{28D_0^7(1-(x/D_0)^4)}<2.4\cdot10^{-6}.
\]
Here we used $\sum_{m>D_0}m^{-8}\le1/(7D_0^7)$ and
$\sum_{j\ge2}u^j/j\le u^2/(2(1-u))$ for $0\le u<1$.
Evaluation at $192$ bits gives
\begin{equation}\label{eq:lbound}
 \big|\mathcal L(829)-689619.765327\big|<4\cdot10^{-6}.
\end{equation}

\subsection{Integration on the short segment}
Use $N=512$. Sum over $\alpha\in\mathcal R$ with $|\alpha|\le N$
using
\[
 R(a+b\ii)=\#\{m\ge2:m\mid a,\ m\mid b,\ m^2<a^2+b^2\}.
\]
The sum of the weights is $131770$. For $|z|\le37$, correct the
finite logarithmic potential by $-c_4z^4$, where
\[
 c_4=(\zeta(4)-1)(S_4-1)
           -\sum_{|\alpha|\le N,\ \alpha\in\mathcal R}
                       R(\alpha)\alpha^{-4}.
\]
The product in the first term again separates the integer first
factor. For $T\ge1$ the number of representatives of length at most
$T$ is bounded by $9T^2/4$ using a square and rotation. Partial
summation gives
$\sum_{|\alpha|>T,\ \alpha\in\mathcal R}|\alpha|^{-4}
\le9/(2T^2)$, valid also for $T<1$ directly by the same counting inequality.
Summing over the first factor $m$ with $T=N/m$ gives
\[
 \sum_{|\alpha|>N,\ \alpha\in\mathcal R}
      R(\alpha)|\alpha|^{-4}
 \le\frac{9}{2N^2}\sum_{m\ge2}m^{-2}
 \le\frac{27}{8N^2}.
\]
Thus the omitted complex logarithms after the correction contribute
at most
\[
 E_{\rm out}=\frac{27\cdot37^8}{16N^6(1-(37/N)^4)}
             <0.000330 .
\]

Compute the real constant at $z_0=-6+35\ii$ using the finite sum,
the real part of the correction and the enclosure for $\mathcal L(829)$.
For the increment from $z_0$ to $z_0+s$ retain the polynomial
$-c_4((z_0+s)^4-z_0^4)$ and expand each finite orbit into its
four points. The four points at distance one have weights
\[
\begin{array}{c|rrrr}
 \alpha&-7+35\ii&-5+35\ii&-6+36\ii&-6+34\ii\\ \hline
 R(\alpha)&1&1&3&1 .
\end{array}
\]
Their combined increment on $-1<s<1$ is
\[
 \log(1-s^2)+3\log(1+\ii s)+\log(1-\ii s),
\]
with the logarithms continuous from zero. Every other weighted
point $\lambda$ in the disk has $|\lambda-z_0|\ge2$. Use the
increment
\[
 -R(\lambda)\sum_{j=1}^{J}\frac1j
                     \left(\frac{s}{\lambda-z_0}\right)^j,
 \qquad J=\begin{cases}36&|\lambda-z_0|<8,\\14&\text{otherwise}.\end{cases}
\]
Its total truncation error over these points is bounded by
\[
 E_{\rm fin}=4\cdot131770\left(
 \frac{2}{37\cdot 2^{37}}+\frac{8}{7\cdot15\cdot8^{15}}\right)
 <2.1\cdot10^{-7}.
\]
Making the centre real subtracts an imaginary constant. Consequently
the outer error is counted once at the evaluation point and at most
once more at the centre. Enlarge each component by
$E_{\rm fin}+2E_{\rm out}<0.00067$, in addition to the ball errors
already carried.

On the left half use nodes $-1+(j/2048)^2$ for $0\le j\le2048$.
Reflect them for the right half. On every interior interval substitute
the entire real interval into the formulas above, using Horner's
rule for the polynomial. Multiply the resulting interval for the
real integrand by the interval length. On either end interval
omit the real term $\log(1-s^2)$ when bounding the modulus and use
the symmetric enclosure with radius
\[
 \sup |a(6+35\ii+s)|\,\exp(-\Im H(s)/(2\pi)),
\]
where the bound is evaluated by interval operations. This controls
the improper integrals without evaluation at a logarithmic
singularity. At $176$ bits the sum of the $4096$ enclosures gives
\[
              -54.6<\mathcal I<-53.4 .
\]
In particular the orientation in \eqref{eq:oratio} is positive.

\section{Two actual side observations}\label{app:side}

For $U$ take $t=0$, $o=1/2$ and $\ell=\Re$. Approach $L_0=1$
directly. Approach $C_0=25$ from the left along the real axis,
detouring above intervening punctures, after first taking $28$
positive turns around $-61$ on a based meridian. Put
\[
 P(x)=\sum_{n\ge4}\beta_0^U(n)\log|1-x^2/n^2|,
\]
omitting zero weights. On the left access the shifted segment is
$[-11.5,-11]$. On the right it runs from $12.5$ to $37$.
The latter has interior weight $\sum_{n=13}^{36}\beta_0^U(n)=57$.
Each upper detour from left to right contributes half its weight
to the log modulus. The right weight at $-61$ is one, giving
the subtraction of $28$. Thus \eqref{eq:central} gives
\[
 \Re w=(\ee-1)\ee^{1/2}
 \cos\frac{P(11)-P(11.5)+P(37)-P(12.5)}{2\pi}
 \ \in(-0.192125,-0.192124).
\]

Here are the error bounds used for the two comparisons. Sum $P$
and $P'$ through $n=160$. For the tail put
\[
 T_j=(\zeta(2j)-1)^2-\sum_{n=4}^{160}\beta_0^U(n)n^{-2j}.
\]
This identity uses the ordered factors $a,b\ge2$. Add
$-\sum_{j=1}^{16}x^{2j}T_j/j$ and its derivative. The two
absolute remainders are at most
\[
 \frac{T_{17}}{1-(x/160)^2}
       \left(\frac{|x|^{34}}{17},\ 2|x|^{33}\right)
\]
componentwise. The expansion of $Z$ at $o$ begins with
$k(o)b(o,0)(z-o)^2/2$, where $b(o,0)=P'(o)/d$.

On $|z-o|\le1/8$ each argument of $K_0^U$ has modulus below
$13$ and distance at least $3/8$ from the integer poles. A bound
for each unscaled kernel is
\[
 B_0=\frac{2}{3/8}\sum_{n=4}^{32}\beta_0^U(n)
          +\frac{26(\zeta(2)-1)^2}{1-(13/32)^2}.
\]
The paired cotangent expansion gives
$|k|\le(8/3+2\zeta(2)/(840^2-1))/(2\pi)<1$ there.
Hence $\norm{\cA}_\infty\le\max(1,2B_0/(2\pi))<300$.
For $\epsilon=2^{-180}$ the Picard bound on the disk and Cauchy's
estimate bound all terms after the quadratic by
\[
 \ee^{300/8}\frac{(8\epsilon)^3}{1-8\epsilon}
       <2.75\cdot10^{-144}.
\]
Using $416$ bits and $m_0=938704234653$ gives
\[
 m_0+0.20710<
 \ee^{280}\frac{\Re Z(o+\epsilon,0)}{\Re w}
 <m_0+0.20712.
\]
For $n=280$ in \eqref{eq:bit}, the real parts at $m=-m_0$ and
$m=-m_0-1$ lie in $(-10,-9)\cdot10^{-124}$ and
$(3.8,3.9)\cdot10^{-123}$, respectively. These two tests at a
common endpoint illustrate a single threshold. The distinct-point
schedule in Lemma~\ref{lem:spiral} uses a separate endpoint for
each comparison.

\subsection*{Reproducibility}
From the source directory run \texttt{python3 -B anc/verify45.py} with \texttt{python-flint} 0.9.0
and SymPy 1.14.0. The program constructs the weights from divisibility,
checks the matrix identities and evaluates both interval certificates.
It reads no numerical tables. The assertions on balls use their full
precision, including when printed values are rounded.

The source archive includes the program, dependency versions and a run log in \texttt{anc/}. These computations verify finite identities and interval enclosures. The identifiability and minimality statements rely on the proofs above.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the complex geometry of integers. He chose to develop the recovery problem for marked loops and one-bit observations as a separate study.

OpenAI's ChatGPT and Codex assisted with the reconstruction arguments, proof review, interval computations, verification programs and drafting. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\renewcommand{\bibliofont}{\small}

\end{document}